\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Sharp entanglement-duality tradeoffs for SU(2)-invariant spin gates},pdfauthor={Mark Gladden},pdfsubject={Mean von Neumann entropy under a worst-case realignment defect}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\op}{op}

\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}

\newcommand{\one}{\mathbf1}
\newcommand{\swap}{\mathrm S}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\title{Sharp entanglement--duality tradeoffs\\for SU(2)-invariant spin gates}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
An exactly SU(2)-invariant unitary on two identical irreducible spins can be exactly dual unitary only if it is SWAP up to phase. We determine the large-spin entanglement frontier when dual unitarity is relaxed in the unnormalized operator norm. For spin $j$, local dimension $d=2j+1$, and realignment-Gram defect at most $\varepsilon$, the largest mean output von Neumann entropy of independent Haar or flat-phase product inputs is $\min\{\log d,\log[1+j(j+1)\varepsilon]\}+O(1)$, uniformly in $\varepsilon\ge0$. The exchange gate $\swap\exp[it\mathbf S_1\cdot\mathbf S_2/j(j+1)]$ at $t=\kappa\sqrt j$ has defect $(1+o(1))\kappa^2/j$ and bounded mean entropy deficit. A Casimir-energy converse and a fractional Schatten-moment construction give the matching bounds; a fourth-order finite-difference approximation controls the critical norm scale. A separate finite-dimensional entropy-transfer theorem replaces independent local phases by established quadratic chirps or binary phase systems at a dimension-independent additive cost. The latter uses $4\lceil\log_2d\rceil$ fair bits for two sites. Extending the fractional estimate uniformly below purity yields a robustness result: if the actual joint seed law loses $B$ nats of Shannon entropy relative to the ideal uniform law, the critical gate still has mean entropy at least $\log d-B-\log(B+2)-C_\kappa$. This permits biased and dependent sampling, while keeping the phase map fixed. An exact modular example tests the dependence scale. These are mean-entropy and existence results, not state-preparation or many-body dynamics claims.
\end{abstract}\vspace{1em}}]

\section{Introduction}\label{sec:intro}
Dual unitarity requires a two-site gate to remain unitary when its four tensor legs are rearranged into a second input--output pairing. Exact continuous symmetry can make that condition highly restrictive. For two equal irreducible SU(2) spins, the relevant two-cut uniqueness result of Li, Han, Grassl, and Zeng~\cite{li2017} implies that the only exactly invariant dual-unitary gates are phase multiples of SWAP. Such gates produce no entanglement from product inputs. This raises a quantitative question: how much worst-case departure from dual unitarity is needed to generate nearly maximal entanglement as the spin grows?

Entangling power and operator entanglement are established gate diagnostics~\cite{zanardi2000,zanardi2001,wang2003}. In particular, actual von Neumann entangling power was already defined in Ref.~\cite{wang2003}; choosing that statistic is not itself a new contribution. Realignment, partial transpose, and SU(2) exchange have also been studied extensively~\cite{breuer2005,ma2007,lu2008}. The close all-spin predecessor of Beane and Farrell~\cite{beane2026} gives rotationally invariant linear-entropy entangling power through realignment and recoupling, and proves local universality for smooth resource functions near identity and SWAP. Their local resource theorem assumes twice differentiability near identity and extends to SWAP by invariance. Output von Neumann entropy can instead contain a $-\tau^2\log\tau^2$ term under an entangling perturbation of amplitude $\tau$ about a product output; this smoothness issue does not concern their exact all-spin linear-entropy formulas. Low and McGinnis~\cite{low2026} analyze stationary eigenphase configurations of linear entangling power. Those results do not impose the worst-case norm budget studied here or determine the large-spin mean-entropy optimum at a growing exchange time. Small realignment-Gram defect need not mean small projective distance to SWAP.

We prove a uniform additive-order frontier over \emph{all} exactly invariant unitary gates, without regularity restrictions on their sector phases. An explicit bilinear exchange family attains the frontier to a bounded entropy error. Its critical time $t\asymp\sqrt j$ is important: the mean entropy deficit is bounded, although the logarithm of the mean purity retains a $\log\log j$ deficit. A fractional moment rather than a purity estimate resolves this difference.

We then prove a finite-dimensional comparison for the \emph{actual mean entropy} of independent local phase systems, valid through any fixed isometry with finite bipartite output and shared deterministic amplitude envelopes. Standard coefficient extraction, matrix moment bounds, and interpolation~\cite{dirksen2011} give this comparison. Its application transfers the spin frontier to known short-seed complex and binary constructions. Random-phase entanglement~\cite{nakata2012,lakshminarayan2014}, design-based entropy bounds~\cite{liu2018}, quadratic chirps, and limited-independence \mbox{signs} all have prior foundations. The contribution here is their specified gate-uniform entropy comparison and its use at the norm-constrained spin frontier, not a new phase design.

A further issue is whether the finite construction survives imperfect randomness. We extend the fractional moment estimate uniformly up to, but excluding, purity and combine it with the standard relative-entropy variational bound~\cite{dupuis2016}. The resulting loss is at most $B+\log(B+2)+O(1)$ for a joint seed Shannon-entropy deficiency $B$, allowing both marginal bias and inter-site dependence. The new application does not replace the independence premise of the general finite comparison by marginal checks alone.

\section{Setup and principal results}\label{sec:setup}
Let $j\in\{\tfrac12,1,\tfrac32,\ldots\}$, $d=2j+1$, and $c=j(j+1)$. Each site is the irreducible spin-$j$ Hilbert space $\mathcal H_j\simeq\C^d$, with $\sum_a(S^a)^2=cI$. Gates are ordinary unitaries on $\mathcal H_j\otimes\mathcal H_j$ obeying
\begin{equation}\label{eq:symmetry}
[U,S_1^a+S_2^a]=0,\qquad a=x,y,z.
\end{equation}
Fix the realignment and partial-transpose conventions
\begin{equation}\label{eq:rearrange}
R(W)_{ac,bd}=W_{ab,cd},\qquad
(W^{T_2})_{ad,cb}=W_{ab,cd}.
\end{equation}
The duality defect is the \emph{unnormalized} operator norm
\begin{equation}\label{eq:defect}
\delta(U)=\norm{R(U)^\dagger R(U)-I}_{\op}.
\end{equation}
In contrast, $\norm W_{2,n}=\norm W_F/d$ denotes normalized two-site Hilbert--Schmidt norm. These norms are not interchangeable.

Inputs are unentangled pure products $\ket{a}\otimes\ket{b}$ with no operational ancillas. Write
\begin{equation}\label{eq:entropy}
\rho_A=\tr_B U\ket{a,b}\bra{a,b}U^\dagger,\quad
S(\rho_A)=-\tr\rho_A\log\rho_A.
\end{equation}
All logarithms are natural. We use two ensembles $\mathcal E$: independent local Haar vectors, denoted $\mathrm H$, and independent flat-phase vectors, denoted $\mathrm P$, with
\begin{equation}\label{eq:phases}
\ket a=d^{-1/2}\sum_{r=1}^d e^{i\phi_r}\ket{e_r},\qquad
\ket b=d^{-1/2}\sum_{s=1}^d e^{i\psi_s}\ket{f_s}.
\end{equation}
The $2d$ phases are mutually independent and uniform on $[0,2\pi)$. Each local basis is arbitrary but fixed before sampling. These are not independent phases on $d^2$ joint amplitudes.

Define the optimized mean entropy
\begin{equation}\label{eq:frontier-def}
H_j^{\mathcal E}(\varepsilon)=
\sup_{\substack{U\ \text{unitary},\ \eqref{eq:symmetry}\\\delta(U)\le\varepsilon}}
\E_{\mathcal E}S(\rho_A).
\end{equation}
For phases the fixed bases are implicit; the bounds below are uniform in their choice.

\begin{theorem}[Uniform additive-order frontier]\label{thm:frontier}
There are absolute constants $C<\infty$ and $j_0$ such that for every allowed $j\ge j_0$, every $\varepsilon\ge0$, and either ensemble above,
\begin{equation}\label{eq:frontier}
\left|H_j^{\mathcal E}(\varepsilon)
-\min\{\log d,\log(1+c\varepsilon)\}\right|\le C.
\end{equation}
At zero budget, $H_j^{\mathcal E}(0)=0$ exactly, for every $j$.
\end{theorem}
This is an optimum in \emph{mean entropy} up to an absolute additive constant. It asserts neither an exact finite-$j$ optimizing gate nor the optimal constant in the entropy deficit.

Let $\swap$ be SWAP and put
\begin{equation}\label{eq:exchange}
X=\mathbf S_1\cdot\mathbf S_2/c,\quad
V_j(t)=e^{itX},\quad U_j(t)=\swap V_j(t).
\end{equation}
Both ordinary unitarity and all three charges in \eqref{eq:symmetry} are exact at every $j,t$.

\begin{theorem}[Critical exchange construction]\label{thm:critical}
For each fixed $K>0$, uniformly on $1\le t\le K\sqrt j$ as $j\to\infty$, with $C_K$ independent of the input ensemble and fixed local bases,
\begin{align}
\delta(U_j(t))&=\frac{t^2}{c}\bigl[1+O_K(j^{-1/2})\bigr],\label{eq:critical-defect}\\
\E_{\mathcal E}S(\rho_A)&\ge
\min\{\log d,2\log t\}-C_K.\label{eq:critical-entropy}
\end{align}
In particular, at $t=\kappa\sqrt j$, for fixed $\kappa>0$,
\begin{equation}\label{eq:critical}
\delta(U_j(t))=(1+o(1))\kappa^2/j,\qquad
\E_{\mathcal E}S(\rho_A)\ge\log d-C_\kappa.
\end{equation}
\end{theorem}
For a strict budget $\varepsilon=a/j$, choose $\kappa^2<a$; the equality $\kappa^2=a$ and an asymptotic equivalence alone do not prove feasibility. Section~\ref{sec:budget} gives one construction valid uniformly for all budgets. Conversely, a mean deficit bounded by a specified $C_*$ requires $\varepsilon=\Omega_{C_*}(1/j)$. Small defect by itself does not force entanglement: SWAP is always an admissible zero-entropy example.

For power-law budgets, \eqref{eq:frontier} also gives
\begin{equation}\label{eq:fraction}
\lim_{j\to\infty}\frac{H_j^{\mathcal E}(j^{-\beta})}{\log(2j+1)}
=\min\{1,(2-\beta)_+\}\quad(\beta\ge0).
\end{equation}
Figure~\ref{fig:frontier} separates this leading limit from its finite-dimensional comparator.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{frontier_comparator.pdf}
\caption{The analytical comparator $\min\{\log d,\log(1+c\varepsilon)\}/\log d$ at $\varepsilon=j^{-\beta}$, and its leading limit. The colored curves are not numerically optimized entropies; Theorem~\ref{thm:frontier} bounds the entropy discrepancy by $C/\log d$.}\label{fig:frontier}
\end{figure}

\section{A universal entropy converse}\label{sec:converse}
\subsection{Casimir energy of the swapped gate}
The total-spin decomposition is multiplicity free, with sectors $J=0,\ldots,2j$. Every invariant unitary is a phase function of $X$, and commutes with $\swap$. Put $V=\swap U$. Choose spherical tensors with
$\tr(T_{\ell m}^\dagger T_{\ell' m'})/d=\delta_{\ell\ell'}\delta_{mm'}$ and invariant scalar contractions
\begin{equation}\label{eq:Q}
Q_\ell=\frac1{\sqrt{2\ell+1}}\sum_{m=-\ell}^{\ell}
(-1)^m T_{\ell m}\otimes T_{\ell,-m}.
\end{equation}
They are orthonormal in $\norm\cdot_{2,n}$; phases can be fixed so that $Q_0=I$ and $Q_1=\sqrt3X$. Write $V=\sum_\ell a_\ell Q_\ell$, with $\sum_\ell|a_\ell|^2=1$. Standard invariant recoupling~\cite{breuer2005} identifies the normalized Choi Schmidt probabilities as $|a_\ell|^2/(2\ell+1)$, each repeated $2\ell+1$ times.

The adjoint Casimir gives
\begin{equation}\label{eq:casimir}
\begin{aligned}
E(V)&:=\sum_{\ell=0}^{2j}\ell(\ell+1)|a_\ell|^2\\
&=\sum_{a=x,y,z}\norm{[S_1^a,V]}_{2,n}^2
=2c(1-\lambda_1),
\end{aligned}
\end{equation}
where covariance defines $\lambda_1$ by
$d^{-1}\tr_2[V^\dagger(S_z\otimes I)V]=\lambda_1S_z$.
Each commutator contributes $2c(1-\lambda_1)/3$, fixing the normalization and showing $1-\lambda_1\ge0$.

Charge conservation relates $1-\lambda_1$ to the same-site charge overlap of $U$. If $G=R(U)R(U)^\dagger$, a direct index contraction gives
\begin{equation}\label{eq:charge-contraction}
\begin{aligned}
\tr[G(S_z\otimes S_z^{\mathrm T})]
&=\sum_{a,b,r,s}s_a s_r|U_{ab,rs}|^2\\
&=\tr[(S_z\otimes I)U(S_z\otimes I)U^\dagger].
\end{aligned}
\end{equation}
The identity part of $G$ contracts to zero. Dividing by $d^2c/3$ and applying trace duality yields
\begin{equation}\label{eq:energy-bound}
E(V)\le2c\chi_j\delta(U),\qquad
\chi_j=\frac{3(\tr|S_z|)^2}{d^2c}\le1.
\end{equation}
Here $\chi_j=3c/d^2$ for integer $j$, and $3d^2/(16c)$ for half-integer $j$. The two realignment Grams have identical spectra. Thus \eqref{eq:energy-bound} uses the operator norm in \eqref{eq:defect}, not an average-norm surrogate.

\subsection{Local Choi measurements and a rotor bound}
Let $S_{\op}(V)$ be the entropy across $AA':BB'$ of
\begin{equation}
\ket{\Psi_V}=(V_{AB}\otimes I_{A'B'})
\ket{\Phi_d}_{AA'}\ket{\Phi_d}_{BB'},
\end{equation}
where both Bell states are normalized. For any independent isotropic pure input ensembles, the local POVM densities $d\ket{a^*}\bra{a^*}$ and $d\ket{b^*}\bra{b^*}$ on the reference systems are complete. The conditional output is exactly $V\ket{a,b}$ with probability density one. Monotonicity of pure-state entanglement on average under these local measurements gives
\begin{equation}\label{eq:choi-bound}
\E S(V\ket{a,b})\le S_{\op}(V).
\end{equation}
Both Haar and flat-phase inputs are isotropic, and output SWAP preserves entropy. The reference systems are only a proof device; there are no ancillas in the input task.

For every $s>0$, the maximum-entropy principle gives
\begin{equation}\label{eq:gibbs}
S_{\op}(V)\le sE(V)+\log Z_j(s),\quad
Z_j(s)=\sum_{\ell=0}^{2j}(2\ell+1)e^{-s\ell(\ell+1)}.
\end{equation}
The elementary comparison
\begin{equation}
(2\ell+1)e^{-s\ell(\ell+1)}
\le e^{s/2}\int_{\ell^2}^{(\ell+1)^2}e^{-su/2}\,du
\end{equation}
implies $Z_j(s)\le2e^{s/2}/s$. Taking $s=(1+E)^{-1}$ yields
\begin{equation}\label{eq:upper}
\begin{aligned}
\E_{\mathcal E}S(\rho_A)
&\le\min\{\log d,\log[2e(1+2c\delta(U))]\}\\
&\le\min\{\log d,\log(1+c\delta(U))\}+\log(4e).
\end{aligned}
\end{equation}
At $\delta=0$, \eqref{eq:energy-bound} forces $a_\ell=0$ for all $\ell>0$, so $V$ is scalar and $U$ is phase-SWAP. This short recovery of the exact boundary is not a new classification: Appendix~\ref{app:rigidity} identifies it with the two-cut theorem of Ref.~\cite{li2017}.

\section{Fractional moments of exchange}\label{sec:fractional}
\subsection{The four rearrangements}
The needed moment estimate is a specialization of rectangular noncommutative Khintchine inequalities. Their row/column form is standard~\cite{pisier2017}; repeated rectangular flattening is explicit in Zhao~\cite{zhao2026}, Theorem~2.8 of version~1 (Lemma~3.3 of version~6).

For a unitary $V$, let $(A_{rs})_{ab}=V_{ab,rs}$ and $M(g,h)=\sum_{r,s}g_rh_sA_{rs}$, where $g,h$ are independent standard circular complex Gaussian vectors. At Schatten exponent three, the row/column inequality has a finite dimension-independent constant $K_3$ and gives
\begin{equation}\label{eq:khintchine}
\begin{split}
\E\norm{\textstyle\sum_r g_rB_r}_3^3
\le K_3^3\biggl[&\tr\Bigl(\sum_r B_rB_r^\dagger\Bigr)^{3/2}\\
&+\tr\Bigl(\sum_r B_r^\dagger B_r\Bigr)^{3/2}\biggr].
\end{split}
\end{equation}
Apply it first in $g$, then in $h$ to each rectangular block row or block column. The terminal Grams have spectra
\begin{equation}\label{eq:four-grams}
dI_d,\quad (V^{T_2})^\dagger V^{T_2},\quad
 dI_d,\quad R(V)R(V)^\dagger.
\end{equation}
For example, the nontrivial block-row Gram is $L^\dagger L$ for $L_{(a,s),(b,r)}=V_{ab,rs}$, a column permutation of $V^{T_2}$. Both $dI_d$ terms follow from ordinary unitarity. Consequently
\begin{equation}\label{eq:gaussian-moment}
\E\norm{M(g,h)}_3^3\le K_3^6
[2d^{5/2}+\norm{R(V)}_3^3+\norm{V^{T_2}}_3^3].
\end{equation}
No new general flattening inequality is asserted here.

Gaussian radii are independent of Haar directions and satisfy $\E\norm g^3=\Gamma(d+3/2)/\Gamma(d)\ge d^{3/2}$. For phases, write $g_r=R_rz_r$ with independent Rayleigh radii of mean $\mu=\sqrt\pi/2$. Conditional Jensen applied to the \emph{whole matrix} gives
$\mu^6\E\norm{M(z,w)}_3^3\le\E\norm{M(g,h)}_3^3$.
After normalization of each input, both ensembles therefore obey
\begin{equation}\label{eq:moment-reduction}
\E_{\mathcal E}\tr\rho_A^{3/2}
\le C_3\left[2d^{-1/2}+\norm{R(V)/d}_3^3
+\norm{V^{T_2}/d}_3^3\right],
\end{equation}
with one absolute finite $C_3$. Right multiplication of $V$ by fixed local basis unitaries preserves both nontrivial singular-value lists; see Appendix~\ref{app:bases}. Thus the phase assertion is uniform in the fixed bases.

For $V=V_j(t)$, the singular values of $V^{T_2}$ equal those of $R(\swap V)$, up to permutations. Hence
\begin{equation}\label{eq:pt-bound}
\norm{V^{T_2}/d}_3^3\le d^{-1}(1+\delta(U_j(t)))^{3/2}.
\end{equation}
It remains to bound the operator-Schmidt fractional moment of $V_j(t)$.

\subsection{An all-rank Racah to Legendre estimate}
The normalized scalar tensors have eigenvalues $q_{\ell,j}(x_J)$ in spin sector $J$, with
\begin{equation}\label{eq:xj}
x_J=\frac{J(J+1)}{2c}-1,\qquad h_J=\frac{2J+1}{d^2}.
\end{equation}
Their standard equal-spin Racah recurrence~\cite{breuer2005,dlmf} represents multiplication by $x$ with tridiagonal coefficients
\begin{equation}\label{eq:racah-rec}
\begin{aligned}
b_{\ell,j}&=-\frac{\ell(\ell+1)}{4c},\\
A_{\ell,j}&=\frac{\ell+1}{\sqrt{(2\ell+1)(2\ell+3)}}
\left[1-\frac{\ell(\ell+2)}{4c}\right].
\end{aligned}
\end{equation}
The edge $A_{2j,j}$ vanishes exactly. If $K_j$ is this finite Jacobi matrix, the coefficient vector of $V_j(t)$ is $a_j(t)=e^{itK_j}e_0$. Extend $K_j$ by zero beyond $2j$, and let $K_\infty$ have zero diagonal and the uncorrected Legendre off-diagonal coefficient. Its evolved vector is
\begin{equation}\label{eq:legendre}
a_{\infty,\ell}(t)=i^\ell\sqrt{2\ell+1}\,j_\ell(t),
\end{equation}
where $j_\ell$ is a spherical Bessel function. Both matrices are bounded self-adjoint operators.

A full-vector estimate, including the removed edge and tail, is
\begin{equation}\label{eq:eta}
\begin{aligned}
\norm{a_j(t)-a_\infty(t)}_2&\le\eta(j,t),\\
\eta(j,t)&=\frac3{4c}\left[t+\frac{2t^2}{\sqrt3}
+\frac23\sqrt{\frac8{15}}t^3\right]\quad(t\ge0).
\end{aligned}
\end{equation}
For completeness, the band comparison is
$\norm{(K_j-K_\infty)v}_2\le(3/4c)\norm{(N+1)^2v}_2$,
where $N=\diag(0,1,\ldots)$. At and beyond the finite edge, $(\ell+1)^2\ge4c$ controls the omitted Legendre entries. In the Legendre representation, $\Lambda=N(N+1)$ acts as $-\partial_x[(1-x^2)\partial_x]$, so
\begin{equation}
\norm{\Lambda a_\infty(s)}_2^2=\tfrac43s^2+\tfrac8{15}s^4.
\end{equation}
The bound $(N+1)^2\le2\Lambda+I$ and unitary Duhamel give \eqref{eq:eta}. This controls all ranks, rather than applying a fixed-degree Racah limit at a growing rank.

The standard global Bessel bound of Krasikov~\cite{krasikov2014}, together with elementary turning-point and tail estimates, gives
\begin{equation}\label{eq:bessel-cubic}
B_{3/2}(t):=\sum_{\ell\ge0}(2\ell+1)|j_\ell(t)|^3\le C_B/t
\quad(t\ge1).
\end{equation}
Appendix~\ref{app:bessel} supplies the three-region argument and the exact hypotheses of the cited inequality. Because the weighted norm
$\norm a_{3,w}=(\sum_\ell|a_\ell|^3/\sqrt{2\ell+1})^{1/3}$
is at most $\norm a_2$, \eqref{eq:eta} implies
\begin{equation}\label{eq:finite-fraction}
\norm{R(V_j(t))/d}_3^3
\le[B_{3/2}(t)^{1/3}+\eta(j,t)]^3\le C_K/t
\end{equation}
for $1\le t\le K\sqrt j$ and large $j$. Indeed $t^{1/3}\eta(j,t)=O_K(j^{-1/3})$ throughout this interval.

Once the defect is bounded, \eqref{eq:moment-reduction}--\eqref{eq:finite-fraction} give
\begin{equation}\label{eq:rho-fraction}
\E_{\mathcal E}\tr\rho_A^{3/2}\le A_K(d^{-1/2}+t^{-1}).
\end{equation}
Since $S\ge S_{3/2}=-2\log\tr\rho^{3/2}$, Jensen yields
\begin{equation}\label{eq:entropy-lower}
\E_{\mathcal E}S\ge\min\{\log d,2\log t\}-2\log(2A_K).
\end{equation}
The critical defect estimate next completes this step without assuming it as an independent hypothesis.

\section{Worst-case defect at the critical time}\label{sec:parametrix}
\subsection{Exact invariant evolution}
Partial time reversal is $\tau(Y)=(I\otimes Y_j)Y^{T_2}(I\otimes Y_j^\dagger)$, where $Y_j\ket m=(-1)^{j-m}\ket{-m}$. With $s_a=S^a/\sqrt c$, direct reversal of second-site products gives
\begin{equation}\label{eq:tau}
\tau(X^{n+1})=T\tau(X^n),\quad
T(Y)=-\sum_a(s_a\otimes I)Y(I\otimes s_a).
\end{equation}
On invariant operators, conservation yields $T=-L_X-D$, where $L_X$ is left multiplication and
$D(Y)=\tfrac12\sum_a[s_a\otimes I,[s_a\otimes I,Y]]$.
This does not assume that partial transpose is multiplicative.

Writing invariant operators as sector vectors, $D=I-W$, with
\begin{equation}\label{eq:weights}
\begin{aligned}
w_J^+&=\frac{(J+1)[d^2-(J+1)^2]}{4c(2J+1)},\\
w_J^-&=\frac{J[d^2-J^2]}{4c(2J+1)},\qquad
w_J^0=\frac{J(J+1)}{4c}.
\end{aligned}
\end{equation}
Here $(WF)_J=w_J^-F_{J-1}+w_J^0F_J+w_J^+F_{J+1}$. Spin selection permits only these three sectors. The diagonal weight follows from $P_J\mathbf S_1P_J=\mathbf JP_J/2$; the row sum and $DX=X/c$ determine the other two. Boundary weights vanish, all weights are nonnegative, and $h_Jw_J^+=h_{J+1}w_{J+1}^-$. Thus $T=W-I-L_x$ is self-adjoint in $\ell^2(h)$.

Exactly,
\begin{equation}\label{eq:y-defect}
y(t)=e^{itT}\one,\qquad
\delta(U_j(t))=\max_{0\le J\le2j}\bigl||y_J(t)|^2-1\bigr|.
\end{equation}
Indeed $\tau(V_j(t))$ has sector eigenvalues $y_J$, while its singular values equal those of $R(\swap V_j(t))$. Their multiplicities are $2J+1$. The maximum in \eqref{eq:y-defect} retains every sector.

\subsection{Finite fourth-order approximation}
Put $q=c^{-1}$ and $\Delta_+=(J+1)/c$, $\Delta_-=-J/c$. The exact step moments are
\begin{equation}\label{eq:moments}
m_n=w_J^+\Delta_+^n+w_J^-\Delta_-^n\quad(1\le n\le10).
\end{equation}
Reduction by $J(J+1)=2c(x+1)$ makes each $m_n$ a polynomial in $q,x$. For example,
\begin{equation}
m_1=-qx,\qquad m_2=q(1-x^2)-q^2x.
\end{equation}
Let $L_r$ be the coefficient of $q^r$ in $-\sum_{n=1}^8m_n\partial_x^n/n!$, for $r=1,\ldots,4$. Define exact polynomials recursively by
\begin{equation}\label{eq:ak}
\begin{aligned}
a_0&=1,\qquad a_k(0,x)=0,\\
\partial_ta_k&=-i e^{itx}\sum_{r=1}^kL_r(e^{-itx}a_{k-r}),
\quad 1\le k\le4.
\end{aligned}
\end{equation}
The time degrees are $0,3,6,9,12$. Set $A_4=\sum_{k=0}^4q^ka_k$ and $Y_4=e^{-itx}A_4$. The operators and polynomial coefficients are provided in Appendix~\ref{app:coefficients}; this is a finite construction, not a convergence assertion for a formal expansion.

\begin{lemma}[Uniform finite remainder]\label{lem:remainder}
For $j\ge1$, $t\ge0$, and $qt^2\le1$,
\begin{equation}\label{eq:remainder}
\norm{y(t)-Y_4(t)}_\infty\le257dq^5(t+t^{15}).
\end{equation}
The squared-modulus coefficients $[q^r](|A_4|^2-1)$ have maximum time degrees $2,4,6,8,14,18,20,24$ for $r=1,\ldots,8$, and the first is $-xt^2$.
\end{lemma}
\begin{proof}
Taylor expansion of the exact differences through order nine has envelope residual
\begin{equation}\label{eq:residual}
\mathcal R_9=\partial_tA_4-i\sum_{n=1}^9\frac{m_n}{n!}
(\partial_x-it)^nA_4.
\end{equation}
The finite recursion cancels every term below $q^5$. Each residual monomial $Cq^rt^px^b$ has $r\ge5$ and $p\le2r+4$. The actual nonzero steps stay inside $[-1,1]$, have size at most $2\sqrt q$, and have total weight at most one. Taylor's integral remainder is therefore bounded by
\begin{equation}\label{eq:taylor-remainder}
\frac{1024q^5}{10!}\norm{(\partial_x-it)^{10}A_4}_\infty.
\end{equation}
Its monomials satisfy the same degree constraints. Taking coefficientwise absolute values, using $|x|\le1$, and integrating yields the exact coefficient sum
\begin{equation}\label{eq:majorant}
C_{\rm res}=\frac{18804526924652586885769}{73443229371832320000}<257.
\end{equation}
For $t\ge1$, each integrated monomial is at most $q^5t^{15}(qt^2)^{r-5}\le q^5t^{15}$; for $t\le1$ it is at most $q^5t$. Unitary Duhamel in $\ell^2(h)$ and $\norm f_\infty\le d\norm f_{2,h}$ prove \eqref{eq:remainder}. The modulus degrees follow by multiplying the five explicit polynomials. Appendix~\ref{app:coefficients} gives their coefficient norms and the exact-arithmetic reproduction procedure.
\end{proof}

For fixed $K$ and $1\le t\le K\sqrt j$, the polynomial coefficient bounds imply
\begin{equation}\label{eq:modulus-small}
\begin{aligned}
\sup_{|x|\le1}\bigl||A_4|^2-1+qxt^2\bigr|&=O_K(j^{-1}qt^2),\\
A_4&=1+O_K(j^{-1/2}).
\end{aligned}
\end{equation}
The cancellations in Lemma~\ref{lem:remainder} matter: a naive $O(q^2t^6)$ estimate would not be relatively small at the critical time. Dividing \eqref{eq:remainder} by $qt^2$ instead gives
\begin{equation}
257dq^4(t^{-1}+t^{13})=O_K(j^{-1/2}).
\end{equation}
Converting vector error to squared-modulus error consequently yields, uniformly in all sectors,
\begin{equation}\label{eq:sector-asymptotic}
|y_J(t)|^2-1=-x_Jt^2/c+O_K(j^{-1/2}t^2/c).
\end{equation}
Since $x_0=-1$ and $|x_J|\le1$, the maximum proves \eqref{eq:critical-defect}. In particular the defect is bounded on this interval, validating \eqref{eq:entropy-lower} and proving Theorem~\ref{thm:critical}. The proof does not need to identify the exact finite-$j$ maximizing sector.

\section{Uniform feasibility for every budget}\label{sec:budget}
Fix $K=1$. A single sufficiently large $j_0$ makes
$\delta(U_j(t))\le2t^2/c$ hold for every $1\le t\le\sqrt j$.
For $x=c\varepsilon$, use three branches:
\begin{enumerate}
\item If $x<2$, use SWAP. Its entropy is zero and the comparator in \eqref{eq:frontier} is at most $\log3$.
\item If $2\le x\le2j$, take $t=\sqrt{x/2}$. The defect is at most $\varepsilon$ and \eqref{eq:entropy-lower} applies.
\item If $x\ge2j$, take $t=\sqrt j$. Its defect is at most $2j/c\le\varepsilon$ and its entropy is at least $\log j-O(1)$.
\end{enumerate}
For the latter two branches, the entropy lower bound is
\begin{equation}
H_j^{\mathcal E}(\varepsilon)\ge
\min\{\log j,\log(x/2)\}-C_1.
\end{equation}
The target comparator exceeds this minimum by at most $\log3$: use $2(1+x)/x\le3$ and $d/j\le3$. Combining with \eqref{eq:upper} proves Theorem~\ref{thm:frontier} with constants independent of $\varepsilon$, including arbitrarily small or large budgets.

More explicitly, if a gate has mean entropy at least $\log d-C_*$, then \eqref{eq:upper} forces
\begin{equation}\label{eq:necessity}
\delta(U)\ge\frac{d e^{-C_*}/(2e)-1}{2c}.
\end{equation}
This is the stated $\Omega_{C_*}(1/j)$ necessity. It is not one universal lower coefficient for all choices of the allowed deficit.

\begin{figure*}[tb]
\centering\includegraphics[width=\textwidth]{critical_controls.pdf}
\caption{Finite-spin spectral controls at $t=\kappa\sqrt j$, obtained from the exact Jacobi evolutions, without constructing a dense $d^2\times d^2$ gate. (a) The ratio $c\delta/t^2$ approaches one. (b) The rescaled operator-Schmidt fractional moment stays of order one, the spectral input to \eqref{eq:rho-fraction}. (c) The deficit of $-\log\E_{\mathrm H}\tr\rho_A^2$ from $\log d$ grows slowly; it is not the actual mean entropy deficit. All points are deterministic floating-point evaluations for $j=8,16,\ldots,2048$. Separate dense checks cover 18 smaller-spin cases. These calculations illustrate the analytic statements, not interval certification or numerical optimization.}\label{fig:controls}
\end{figure*}

% Ready-to-include contribution.  Main text is typeset at \input time.
% After the manuscript's \appendix, call \FiniteEntropyAppendix once.
% Requires amsmath, amssymb, amsthm and theorem/proposition/corollary environments.
% No nonstandard mathematical macros are used.  Labels use fe-.
% Reuses main bibliography keys dirksen2011 and liu2018; other keys use fe-.

\section{Finite randomness and mean entropy}
\label{sec:fe-transfer}

The continuous-phase frontier also holds for established finite phase
ensembles.  The useful intermediate statement is a comparison of actual
\emph{mean von Neumann entropies} through every fixed isometry.  It applies
even when the reference ensemble has low output entropy.  Its tools are
standard coefficient extraction, row and column estimates, and
noncommutative interpolation; related machinery is developed by
Dirksen and Ricard~\cite{dirksen2011}.
The moment-to-entropy connection is likewise established
\cite{liu2018}.  The point here is the explicit gate-uniform comparison,
with constants tending to one at the normalized entropy endpoint, and its
application to the norm-constrained spin frontier.

At site $r=1,\ldots,k$, fix a basis of $\mathbb C^{d_r}$ and deterministic
complex amplitudes $v_{r,i}$ with $\sum_i|v_{r,i}|^2=1$.  A local phase
system $z^{(r)}$ produces
\begin{equation}
 |\psi_r\rangle=\sum_{i=1}^{d_r}v_{r,i}z^{(r)}_i|i\rangle,
 \qquad |z^{(r)}_i|=1.
 \label{eq:fe-input}
\end{equation}
Sites are sampled independently; coordinates within a site need not be
independent or have zero mean.  Fix an isometry
$V:\bigotimes_r\mathbb C^{d_r}\longrightarrow\mathcal H_A\otimes\mathcal H_B$,
where both output spaces are finite dimensional.  Its output coefficient
matrix $F$ satisfies $\rho_A=FF^\dagger$ and $\operatorname{tr}\rho_A=1$
for every sample.  All bases, amplitudes, and $V$ are fixed independently of
the sampled seeds.  We use unnormalized Schatten norms and natural logarithms.

Call $K$ a fourth-form constant of $z=(z_i)_{i=1}^d$ if
\begin{align}
 \mathbb E\overline z_i z_j&=\delta_{ij},\label{eq:fe-orthogonal}\\
 \mathbb E\left\|\sum_i z_i A_i\right\|_4^4
 &\le K\max\{\operatorname{tr}Q^2,\operatorname{tr}P^2\}
 \label{eq:fe-fourth-form}
\end{align}
for every family of finite rectangular complex matrices $A_i$ of a common
shape, where $Q=\sum_i A_i^\dagger A_i$ and $P=\sum_i A_i A_i^\dagger$.
Requiring all matrix sizes is essential to a dimension-uniform statement.

\begin{theorem}[Finite mean-entropy transfer]
\label{thm:fe-transfer}
Let $\mathcal E$ and $\mathcal D$ be product ensembles of the form
\eqref{eq:fe-input}, with the same bases, amplitudes, and isometry.
Suppose their local systems have fourth-form constants $K_{E,r}$ and
$K_{D,r}$.  Write
$M_X(\alpha)=\mathbb E_X\operatorname{tr}\rho_A^\alpha$ and
$K_X=\prod_{r=1}^kK_{X,r}$.  For $1\le\alpha\le2$,
\begin{equation}
 K_E^{-(\alpha-1)}M_E(\alpha)
 \le M_D(\alpha)
 \le K_D^{\alpha-1}M_E(\alpha).
 \label{eq:fe-moment-transfer}
\end{equation}
Consequently, with $S(\rho)=-\operatorname{tr}\rho\log\rho$,
\begin{equation}
 -\sum_r\log K_{D,r}
 \le \mathbb E_D S(\rho_A)-\mathbb E_E S(\rho_A)
 \le \sum_r\log K_{E,r}.
 \label{eq:fe-entropy-transfer}
\end{equation}
\end{theorem}

The proof in Appendix~\ref{app:fe-proof} acts on the full spaces
$L_p(\Omega;S_p)$, rather than interpolating an unspecified coefficient
subspace.  The factor $K_X^{\alpha-1}$ and pointwise normalization make
right differentiation at $\alpha=1$ possible.  Neither equality of mean
purity nor an arbitrary constant-factor moment estimate would alone give
this conclusion.  The error is independent of input and output dimensions
when the local constants are bounded, but grows with the number of sites.
The theorem does not cover seed-adapted gates, random normalization after
postselection, or correlated sites specified only through their marginals.

\subsection{Complex and binary phase systems}

A complex balanced fourth system satisfies
\begin{equation}
 \mathbb E\overline z_i z_j\overline z_\ell z_m
 =\mathbf1_{\{\!\{i,\ell\}\!\}=\{\!\{j,m\}\!\}},
 \label{eq:fe-balanced}
\end{equation}
as well as \eqref{eq:fe-orthogonal}.  Independent uniform phases are one
example.  A binary even-fourth system has real coordinates $z_i\in\{-1,1\}$,
orthonormal second moments, and fourth product expectation one precisely
when every index has even multiplicity, and zero otherwise.
These binary moments differ from \eqref{eq:fe-balanced}.

\begin{proposition}[Local constants]
\label{prop:fe-constants}
For $d$ coordinates, the respective optimal constants in the all-matrix
inequality \eqref{eq:fe-fourth-form} are
\begin{equation}
 \begin{aligned}
 C_d&=2-\frac1d &&\text{(complex balanced)},\\
 B_d&=3-\frac2d &&\text{(binary even fourth)}.
 \end{aligned}
 \label{eq:fe-constants}
\end{equation}
Optimality here concerns the fourth-form inequality, not the final
entropy losses.
\end{proposition}

For two equal-dimensional sites, Theorem~\ref{thm:fe-transfer} therefore gives
\begin{align}
 |\mathbb E_{\mathrm{chirp}}S-\mathbb E_{\mathrm{phase}}S|
 &\le2\log C_d<2\log2,\label{eq:fe-complex-loss}\\
 -2\log B_d\le
 \mathbb E_{\mathrm{binary}}S-\mathbb E_{\mathrm{phase}}S
 &\le2\log C_d.\label{eq:fe-binary-loss}
\end{align}
Any two balanced complex systems have exactly the same mean output purity
for a fixed $V$ and any common deterministic amplitude envelopes: purity
is balanced fourth degree in each site's coordinates.  This equality
does not extend automatically to mean entropy or noninteger moments.

For completeness, the following familiar constructions realize these
hypotheses in every dimension $d\ge2$.

\paragraph{Quadratic complex phases.}
Choose an odd prime $d\le q<2d$, use distinct labels
$r\in\{0,\ldots,d-1\}\subset\mathbb F_q$, and set
\begin{equation}
 z_r(a,b)=\exp\!\left(\frac{2\pi\mathrm i}{q}(ar+br^2)\right),
 \qquad (a,b)\sim\operatorname{Unif}(\mathbb F_q^2).
 \label{eq:fe-chirp}
\end{equation}
Field expressions in the exponential are interpreted modulo $q$.
Character orthogonality gives \eqref{eq:fe-orthogonal} and
\eqref{eq:fe-balanced}.  This construction and its pair-sum/pair-square
proof already appear in Iosue, Sharma, Gullans, and Albert,
Theorem~C.9 and Lemma~C.10~\cite{fe-IosueCV}; see also Iosue, Mooney,
Ehrenberg, and Gorshkov, Theorem~2.7~\cite{fe-IosueToric}, including their
correction to distinct-support weights in dimension two.
We specify the uniform \emph{seed pushforward}, without assuming that
different seeds label distinct physical states.  Two independent sites
use four uniform field elements, of seed entropy $4\log_2 q$ bits.
For odd $q$ this is an entropy count, not an exact fixed-length fair-bit
sampler without rejection.

\paragraph{Binary phases from the cube map.}
Let $m=\lceil\log_2d\rceil$, $q=2^m$, and choose any $d$ distinct labels
$r\in\mathbb F_q$.  With the field trace to $\mathbb F_2$, define
\begin{equation}
 z_r(a,b)=(-1)^{\operatorname{Tr}_{\mathbb F_q/\mathbb F_2}(ar+br^3)},
 \qquad (a,b)\sim\operatorname{Unif}(\mathbb F_q^2).
 \label{eq:fe-binary}
\end{equation}
These signs have exactly the required second and even fourth moments.
Two independently seeded sites use exactly $4m$ unbiased bits.  If label
$r=0$ is included, its sign is identically $+1$, so the unmodified
coordinates are not asserted to be unbiased four-wise independent signs.
Multiplication by one independent global sign per site restores the odd
moment conditions and changes no physical input state.
The Gold/APN and Sidon mechanisms are established
\cite{fe-CarletPicek}; limited-independence BCH/Rademacher systems also
have earlier applications~\cite{ailon2007}; four-wise binary-phase quantum states with short
seeds also predate this work~\cite[Corollary~29]{fe-Ghosh2026}.
The seed count makes no assertion about optimal randomness or
circuit-efficient preparation of arbitrary spin states.

\subsection{Transfer of the spin frontier}

Use flat amplitudes, $d=2j+1$, and $c=j(j+1)$.  Let $H_j^D(\varepsilon)$
denote the supremum of the mean output entropy over the same ordinary
unitary, exactly $\mathrm{SU}(2)$-invariant gates and the same realignment
defect budget as in the continuous-phase frontier, but with local ensemble
$D$.  The input bases may be arbitrary and fixed before seed sampling.

\begin{corollary}[Finite-seed frontier]
\label{cor:fe-frontier}
For either \eqref{eq:fe-chirp} or \eqref{eq:fe-binary}, sampled independently
at the two sites,
\begin{equation}
 H_j^D(\varepsilon)
 =\min\{\log(2j+1),\log(1+j(j+1)\varepsilon)\}+O(1)
 \label{eq:fe-frontier}
\end{equation}
uniformly for sufficiently large $j$ and all $\varepsilon\ge0$.
The same critical exchange family at $t=\kappa\sqrt j$ retains its
realignment defect $(1+o(1))\kappa^2/j$ and its bounded mean entropy
deficit.  Its additional guaranteed entropy loss is at most $2\log C_d$
for chirps and $2\log B_d$ for binary phases.
\end{corollary}

\begin{proof}
The inequalities \eqref{eq:fe-complex-loss}--\eqref{eq:fe-binary-loss} hold
uniformly for each admissible gate.  Taking suprema transfers the
continuous-phase frontier, and applying the same inequalities directly
to the exchange gate transfers its entropy bound.  Changing the input
ensemble does not change the gate or its defect.
\end{proof}

There is also a limited probability consequence.  If the critical-gate
estimate is $M_{\mathrm{phase}}(3/2)\le A_\kappa d^{-1/2}$, then, with
$K_d=C_d$ or $B_d$, \eqref{eq:fe-moment-transfer} and Markov's inequality give
\begin{equation}
 \Pr_D\{S(\rho_A)\le\log d-u\}
 \le\min\{1,K_d A_\kappa e^{-u/2}\},\qquad u\ge0.
 \label{eq:fe-tail}
\end{equation}
Indeed $S(\rho)\ge-2\log\operatorname{tr}\rho^{3/2}$.
This bound does not tend to zero with dimension at a fixed deficit $u$;
the continuous-phase concentration statement is not being transferred.

% The parent manuscript calls this macro after its own \appendix.
\newcommand{\FiniteEntropyAppendix}{%
\section{Proof of finite mean entropy transfer}
\label{app:fe-proof}

\subsection{A full-space coefficient map}

Let $(e_i)_{i=1}^d$ and $(f_i)_{i=1}^d$ be the source and target
orthonormal scalar systems on probability spaces $\Omega_E$ and $\Omega_D$.
For an arbitrary matrix-valued function $F$, set
\begin{equation}
 A_i=\mathbb E_E\overline e_iF,\qquad
 Q=\sum_iA_i^\dagger A_i,\qquad P=\sum_iA_iA_i^\dagger,
 \label{eq:fe-coefficients}
\end{equation}
and define the linear map on the \emph{whole} function space by
\begin{equation}
 (TF)(y)=\sum_i f_i(y)A_i.
 \label{eq:fe-full-map}
\end{equation}
For a fixed column vector $u$, vector-valued Bessel gives
$\sum_i\|A_i u\|^2\le\mathbb E_E\|F u\|^2$.
Applying the same argument to $F^\dagger$ and $(\overline e_i)$ gives
\begin{equation}
 Q\preceq\mathbb E_E F^\dagger F,
 \qquad P\preceq\mathbb E_E FF^\dagger.
 \label{eq:fe-bessel}
\end{equation}
For positive matrices $A\preceq B$, write $B=A+C$ to see
$\operatorname{tr}B^2-\operatorname{tr}A^2
=2\operatorname{tr}AC+\operatorname{tr}C^2\ge0$.
Thus Hilbert--Schmidt Jensen yields
\begin{equation}
 \max\{\operatorname{tr}Q^2,\operatorname{tr}P^2\}
 \le\mathbb E_E\|F\|_4^4.
 \label{eq:fe-trace-bessel}
\end{equation}
No commutativity or positivity of $F$ is assumed.
Target orthogonality and Bessel give the first endpoint below; the target
fourth-form bound and \eqref{eq:fe-trace-bessel} give the second:
\begin{equation}
 \|T\|_{L_2(S_2)\to L_2(S_2)}\le1,
 \qquad
 \|T\|_{L_4(S_4)\to L_4(S_4)}\le K_D^{1/4}.
 \label{eq:fe-endpoints}
\end{equation}
The source fourth-form constant is not used in this direction.

Here is an explicit interpolation argument for these full spaces.
Pad rectangular matrices with zero blocks to make them square, without
changing any Schatten norm.  Fix $2<p<4$ and
$1/p=(1-\theta)/2+\theta/4$.
For simple matrix fields of unit norms $\|F\|_{L_p(S_p)}=1$ and
$\|G\|_{L_{p'}(S_{p'})}=1$, take polar decompositions $F=U|F|$,
$G=W|G|$ and form the analytic families
\begin{align}
 F_z&=U|F|^{p((1-z)/2+z/4)},\\
 G_z&=W|G|^{p'((1-z)/2+3z/4)}.
 \label{eq:fe-polar-families}
\end{align}
Zero singular values are assigned zero on their kernel; all real parts
of the exponents are positive on the closed strip.
On $\operatorname{Re}z=0$, both fields have $L_2(S_2)$ norm one.
On $\operatorname{Re}z=1$, their norms in $L_4(S_4)$ and
$L_{4/3}(S_{4/3})$, respectively, are one.
Apply the three-lines theorem to the analytic bilinear pairing
$h(z)=\mathbb E_D\operatorname{tr}[G_z(TF_z)]$.
H\"older and \eqref{eq:fe-endpoints} give
$|h(\mathrm it)|\le1$ and $|h(1+\mathrm it)|\le K_D^{1/4}$.
Since $F_\theta=F$, $G_\theta=G$, duality yields
$\|TF\|_{L_p(S_p)}\le K_D^{\theta/4}\|F\|_{L_p(S_p)}$.
Simple-function approximation extends this estimate to the full spaces,
including continuous phase measures.  The endpoint cases are already
\eqref{eq:fe-endpoints}.  Since $\theta p/4=p/2-1$, we obtain
\begin{equation}
 \mathbb E_D\|TF\|_p^p
 \le K_D^{p/2-1}\mathbb E_E\|F\|_p^p,
 \qquad 2\le p\le4.
 \label{eq:fe-p-transfer}
\end{equation}

\subsection{Tensorization and differentiation}

The fixed isometry and amplitudes give a multilinear coefficient matrix
\begin{equation}
 F(z^{(1)},\ldots,z^{(k)})
 =\sum_{i_1,\ldots,i_k}
 z^{(1)}_{i_1}\cdots z^{(k)}_{i_k}A_{i_1\cdots i_k}.
 \label{eq:fe-multilinear}
\end{equation}
Applying \eqref{eq:fe-full-map} to one variable replaces its scalar system
exactly, leaving its coefficient matrices unchanged.
Apply \eqref{eq:fe-p-transfer} at that site and integrate the remaining
variables.  Product measures permit iteration over all sites, producing
$\prod_rK_{D,r}^{p/2-1}$.
Taking $p=2\alpha$ and using
$\|F\|_{2\alpha}^{2\alpha}=\operatorname{tr}(FF^\dagger)^\alpha$
proves the upper bound in \eqref{eq:fe-moment-transfer}.
Interchanging source and target proves the lower bound.

The amplitudes are normalized, all coordinates have modulus one, and
$V$ is an isometry.  Hence $M_E(1)=M_D(1)=1$ pointwise before averaging.
In finite output dimension, right differentiation under expectation is
justified by $x^\alpha|\log x|\le1/e$ for $x\in[0,1]$ and $\alpha\ge1$,
with $0\log0=0$.  Thus
$M_X'(1)=-\mathbb E_X S(\rho_A)$.
Subtract the common value one in both inequalities
\eqref{eq:fe-moment-transfer}, divide by $\alpha-1$, and let
$\alpha\downarrow1$ to obtain \eqref{eq:fe-entropy-transfer}, with the
stated signs.  This proves Theorem~\ref{thm:fe-transfer} even for outputs
with nontrivial kernels.

\subsection{Fourth forms and finite constructions}

For coefficient matrices $A_i$, abbreviate
\begin{equation}
 A=\operatorname{tr}Q^2,\quad B=\operatorname{tr}P^2,\quad
 C=\sum_i\operatorname{tr}(A_i^\dagger A_i)^2.
 \label{eq:fe-ABC}
\end{equation}
The balanced pairings in \eqref{eq:fe-balanced} give
\begin{equation}
 \mathbb E\left\|\sum_i z_i A_i\right\|_4^4=A+B-C.
 \label{eq:fe-complex-form}
\end{equation}
Hilbert-space Cauchy--Schwarz gives $A\le dC$ and $B\le dC$.
Writing $M=\max(A,B)$ therefore bounds \eqref{eq:fe-complex-form} by
$(2-1/d)M$.
For binary even-fourth moments the extra pairing instead gives
\begin{align}
 \mathbb E\left\|\sum_i z_i A_i\right\|_4^4&=A+B+T-2C,\\
 T&=\sum_{i,j}\operatorname{Re}\operatorname{tr}[(A_i^\dagger A_j)^2].
 \label{eq:fe-binary-form}
\end{align}
For every square $N$, $|\operatorname{tr}N^2|\le\operatorname{tr}N^\dagger N$.
Consequently $T\le\sum_{i,j}\|A_i^\dagger A_j\|_2^2=B$, and the last
form is at most $(3-2/d)M$.
Both constants are attained by the scalar choice $A_i=1$:
$A=B=d^2$, $C=d$, and the moments are $2d^2-d$ and $3d^2-2d$.
This proves Proposition~\ref{prop:fe-constants}; the proof does not assert
that subsequent interpolation and entropy differentiation are sharp.

For \eqref{eq:fe-chirp}, a balanced fourth expectation survives averaging
if and only if
$r+u=s+v$ and $r^2+u^2=s^2+v^2$ in $\mathbb F_q$.
As $2$ is invertible, these equalities give $ru=sv$.
Thus $(r,u)$ and $(s,v)$ have the same sum and product, so they are the
same unordered pair, with multiplicities.  The second moment follows
already from the coefficient of $a$.

For \eqref{eq:fe-binary}, the nondegenerate trace character gives
$\mathbb E z_rz_s=\delta_{rs}$.  A fourth product survives precisely when
\begin{equation}
 r+s+u+v=0,\qquad r^3+s^3+u^3+v^3=0.
 \label{eq:fe-character-conditions}
\end{equation}
Substitute $v=r+s+u$ into the second equation.  In characteristic two it
reduces to $(r+s)(r+u)(s+u)=0$.
One pair is therefore equal, and the first equation forces the remaining
pair equal.  Conversely, every even-multiplicity tuple survives.
Restriction to any subset of distinct field labels preserves both
moment identities.

\subsection{Why site independence cannot be omitted}

There is an exact counterexample with unchanged local design marginals.
For an odd prime $q$, use full $q$-dimensional chirps with flat amplitudes
and the permutation unitary
\begin{equation}
 U_{\mathrm{mix}}|r,s\rangle=|r+s,r-s\rangle,
 \qquad r,s\in\mathbb F_q.
 \label{eq:fe-mixer}
\end{equation}
Writing $x=r+s$, $y=r-s$, the input phase polynomial becomes
\begin{equation}
 \frac{a+a'}2x+\frac{a-a'}2y
 +\frac{b+b'}4(x^2+y^2)+\frac{b-b'}2xy.
 \label{eq:fe-mixed-phase}
\end{equation}
If $b=b'$, the output coefficient matrix factors, giving entropy zero.
If $b\ne b'$, it is a normalized Fourier matrix up to local diagonal
unitaries and a permutation: $FF^\dagger=I/q$, so $S=\log q$.
Independent seeds thus give
\begin{equation}
 \mathbb E_{\mathrm{independent}}S=(1-1/q)\log q.
 \label{eq:fe-independent-entropy}
\end{equation}
In contrast, sharing a uniform curvature $b$ between the sites while
keeping the slopes independent preserves each complete local design
distribution but makes every output a product.  The gap in
\eqref{eq:fe-independent-entropy} is unbounded.  This is a test of the
independence hypothesis in the general theorem, not an
$\mathrm{SU}(2)$-invariant gate construction.
}

\section{Imperfect phase sampling}\label{sec:information}
The ideal laws in Section~\ref{sec:fe-transfer} use independent uniform seeds. We now keep the physical phase map and gate fixed, but allow any joint law on those same seeds. This changes the question from exact moment matching to the amount of sampling information that can be lost. The argument uses the standard Gibbs variational inequality, as in Dupuis et al.~\cite[Lemma~2.5 and Eqs.~(2.7)--(2.11), arXiv v2]{dupuis2016}; its combination with the spin-gate moment estimate is the application here.

Let $P$ be uniform on the four-field-element seed set $\Omega$ of either construction, and let $Q$ be any probability law on $\Omega$, with zero-probability seeds allowed. Define
\begin{equation}\label{eq:seed-budget}
\begin{aligned}
 B&=D_{\rm KL}(Q\Vert P)=\sum_{\omega}Q_\omega\log\frac{Q_\omega}{P_\omega}\\
  &=\log|\Omega|-H(Q),\qquad
 H(Q)=-\sum_\omega Q_\omega\log Q_\omega.
\end{aligned}
\end{equation}
We use $0\log0=0$. Since $P$ has full support, every such $Q$ has finite $B$. The seed-to-state map need not be injective. Entropy in~\eqref{eq:seed-budget} is classical seed entropy, not quantum output entropy.

\begin{theorem}[Information-budget robustness]\label{thm:seed-budget}
Fix $\kappa>0$. For either finite phase construction, there are constants $C_\kappa<\infty$ and $j_\kappa$ such that for all allowed $j\ge j_\kappa$ and every joint seed law $Q$, the critical exchange gate $U_j(\kappa\sqrt j)$ satisfies
\begin{equation}\label{eq:seed-robust}
 \E_Q S(\rho_A)\ge
 \log d-B-\log(B+2)-C_\kappa.
\end{equation}
The constants are independent of $Q$, $j$, and the fixed local bases. The same gate has defect $(1+o(1))\kappa^2/j$.
\end{theorem}
Thus a bounded loss of total seed Shannon entropy preserves a bounded mean output-entropy deficit without independence between sites or exact marginal design laws. The constants are finite analytic constants, not reported numerical laboratory tolerances. The theorem concerns imperfections in the sampling probabilities on the specified seed set. It does not cover phase-setting errors, seed-adapted gates, symmetry breaking, or postselection.

For binary phases, $|\Omega|=2^{4m}$ with $m=\lceil\log_2d\rceil$, so the sufficient resource is $H(Q)\ge4m\log2-B$. For chirps, $|\Omega|=q^4$. If the site seeds are denoted by $A,B_0$ (to distinguish the second seed from the budget $B$), the exact chain rule reads
\begin{equation}\label{eq:seed-chain}
\begin{split}
D_{\rm KL}(Q\Vert P_A P_{B_0})={}&I_Q(A;B_0)\\
 &+D_{\rm KL}(Q_A\Vert P_A)\\
 &+D_{\rm KL}(Q_{B_0}\Vert P_{B_0}).
\end{split}
\end{equation}
The budget therefore accounts for both marginal bias and dependence. Large marginal seed entropies alone do not control it.

\subsection{Moment proof and its endpoint}
For a finite reference law $P_\omega>0$, any density matrices $\rho_\omega$ of dimension $d$, and any $s>0$, put $D_\omega=\log d-S(\rho_\omega)$. The spectral R\'enyi inequality gives
\begin{equation}\label{eq:deficit-moment}
 e^{sD_\omega}\le d^s\tr\rho_\omega^{1+s}.
\end{equation}
For $Z=\E_P e^{sD}$, the tilted probability $R_\omega=P_\omega e^{sD_\omega}/Z$ is strictly positive. Expanding $D_{\rm KL}(Q\Vert R)\ge0$ gives
\begin{equation}\label{eq:gibbs-deficit}
 \E_QD\le\frac{D_{\rm KL}(Q\Vert P)+\log\E_Pe^{sD}}{s}.
\end{equation}
This proof includes zero eigenvalues and zero weights in $Q$.

The established $3/2$ moment and finite transfer already give the useful bound
\begin{equation}\label{eq:half-budget}
 \E_QS\ge\log d-2B-2\log(K_d A_\kappa),
\end{equation}
where $K_d=C_d$ for chirps and $K_d=B_d$ for binary phases, and $A_\kappa$ is the continuous-phase moment constant. To improve its coefficient of $B$, a variable-exponent estimate is needed. Appendix~\ref{app:uniform-moments} proves, with one $L_\kappa\ge1$ and one spin threshold, simultaneously for $1/2\le s<1$,
\begin{equation}\label{eq:uniform-mgf}
 d^s\E_P\tr\rho_A^{1+s}\le\frac{L_\kappa}{1-s}.
\end{equation}
This is a new extension of the cubic argument. It follows by applying the same four-Gram estimate at Schatten exponent $2+2s$ and keeping the dependence on the exponent in the three-region Bessel sum. It is not interpolation between the cubic moment and the logarithmically divergent purity bound.

Combining~\eqref{eq:deficit-moment}--\eqref{eq:uniform-mgf}, choose $s=(B+1)/(B+2)$. Then
\begin{equation}
 \E_QD\le B+\log(B+2)+1+\log2+2\log L_\kappa,
\end{equation}
since $B/(B+1)\le1$ and $\log(B+2)/(B+1)\le\log2$. This proves Theorem~\ref{thm:seed-budget}. We do not set $s=1$: the purity endpoint retains a logarithmic dimension loss.

The same argument is uniform on $1\le t\le\sqrt j$ with $d$ in~\eqref{eq:uniform-mgf} replaced by $\min(d,t^2)$. Applying the three-branch budget construction in Section~\ref{sec:budget} gives a useful lower guarantee: for every $\varepsilon\ge0$, one can choose a fixed admissible gate, before drawing any seeds, such that every $Q$ obeys
\begin{equation}\label{eq:imperfect-frontier-lower}
 \begin{split}
 \E_QS\ge{}&\min\{\log d,\log(1+c\varepsilon)\}\\
           &-B-\log(B+2)-C.
 \end{split}
\end{equation}
Here $C$ is absolute for large enough $j$. This is an achievable lower bound. The optimized-frontier upper bound in Theorem~\ref{thm:frontier} is not extended to arbitrary biased or correlated $Q$, which need not satisfy its independent isotropic-input hypothesis.

As a concrete sampling model, let the $4m$ binary seed bits be independent with probability $1/2+e$ of one, $|e|<1/2$. Then
\begin{equation}\label{eq:bit-bias}
\begin{aligned}
 B={}&4m\big[(\tfrac12+e)\log(1+2e)\\
 &\hspace{3em}+(\tfrac12-e)\log(1-2e)\big]\\
 ={}&8me^2+O(me^4)\qquad(e\to0).
\end{aligned}
\end{equation}
Hence $e=O(m^{-1/2})$ is sufficient for a bounded entropy deficit. This is not a claim that an unknown source's Shannon entropy can be certified from a few samples.

\subsection{An exact dependence curve}\label{sec:collision-info}
The modular mixer already used to test independence gives a precise control. For odd prime $q$, use $U_{\rm mix}|r,s\rangle=|r+s,r-s\rangle$ and full chirps. Take the two slopes uniform and independent of each other and of the curvature pair. Choose the curvature coefficients with joint law
\begin{equation}\label{eq:curvature-law}
 Q_p(b,b')=\begin{cases}
 p/q,&b=b',\\
 (1-p)/[q(q-1)],&b\ne b',
 \end{cases}\quad 0\le p\le1.
\end{equation}
Both local full seed laws remain exactly uniform. The output calculation in Appendix~\ref{app:fe-proof} gives entropy zero on $b=b'$ and $\log q$ otherwise. Therefore
\begin{equation}\label{eq:exact-info-curve}
\begin{aligned}
 \log q-\E_{Q_p}S&=p\log q,\\
 I_{Q_p}(A;B_0)&=p\log(qp)\\
 &\quad +(1-p)\log\frac{q(1-p)}{q-1}.
\end{aligned}
\end{equation}
The second expression is the binary relative entropy $\operatorname{kl}(p\Vert1/q)$. At $p=1/q$ the seeds are independent; at $p=1$, a shared curvature makes every output a product while retaining perfect local design moments.

For any seed law with collision probability $p$, grouping diagonal and off-diagonal events in the log-sum inequality gives $D_{\rm KL}(Q\Vert P)\ge\operatorname{kl}(p\Vert1/q)$. Equality is attained by~\eqref{eq:curvature-law} with the slope law just specified. Thus, under information budget $0\le b<\log q$, the worst mean entropy for this mixer is exactly $(1-p_b)\log q$, where $p_b\in[1/q,1)$ is the unique root $\operatorname{kl}(p_b\Vert1/q)=b$ on that interval. For $b\ge\log q$, the minimum is zero.

Writing $h_2(p)=-p\log p-(1-p)\log(1-p)$ gives
\begin{equation}\label{eq:collision-gap}
 p\log q=I_{Q_p}+h_2(p)+(1-p)\log(1-1/q)
 \le I_{Q_p}+\log2.
\end{equation}
For fixed $b>0$, $p_b\to0$ and $p_b\log q\to b$ as $q\to\infty$. If $b\to\infty$ with $b=o(\log q)$, the loss is $b+o(b)$. Hence a leading coefficient below one with an $o(b)$ remainder is impossible uniformly over all phase-design gates. This tests the information scale in~\eqref{eq:seed-robust}; it does not establish coefficient optimality within the SU(2) exchange family, because the mixer is not asserted to be SU(2)-invariant.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{information_budget.pdf}
\caption{Exact modular-mixer deficit $\log q-\E_QS=p\log q$. For $0\le b<\log q$, the curves use the larger root of $\operatorname{kl}(p\Vert1/q)=b$; for $b\ge\log q$, they saturate at $p=1$. The zero-budget deficit is $(\log q)/q$. The diagonal is the fixed-budget large-$q$ limit. These finite-law formulas are not SU(2) gate simulations.}\label{fig:information}
\end{figure}

\section{Interpretation and limits}\label{sec:limits}
\subsection{Why purity gives the wrong critical deficit}
Let $P_W=\norm{R(W)/d}_4^4$. The established Haar entangling-power identity~\cite{wang2003,lu2008} is
\begin{equation}\label{eq:haar-purity}
\E_{\mathrm H}\tr\rho_A^2=\frac{2d}{(d+1)^2}
+\left(\frac d{d+1}\right)^2(P_U+P_{U\swap}).
\end{equation}
Ordinary unitarity and \eqref{eq:defect} give $P_U\le(1+\delta^2)/d^2$. For exchange, the all-rank estimate also controls the fourth norm and yields, at $t=\kappa\sqrt j$,
\begin{equation}\label{eq:purity-asymptotic}
\E_{\mathrm H}\tr\rho_A^2\sim\frac{\log j}{8\kappa^2j}.
\end{equation}
Appendix~\ref{app:purity} proves the coefficient using a spherical-Bessel identity. Thus $-\log\E\tr\rho_A^2=\log d-\log\log j+O_\kappa(1)$, while Theorem~\ref{thm:critical} gives bounded deficit for $\E S(\rho_A)$. Figure~\ref{fig:controls}(c) illustrates the former quantity only. No equality is asserted among these two statistics, $\E[-\log\tr\rho_A^2]$, and $S(\E\rho_A)$. The Haar identity must not be reused for local phases, whose fourth moments differ.

\subsection{Coherent inputs and exact rigidity}
The high entropy is ensemble dependent. A moving spin-coherent product approximation to exchange has vector error at most $r=t/(j+1)$, uniformly in the two initial directions. For small $r$, entropy continuity gives
\begin{equation}\label{eq:coherent}
S(\rho_A)\le h_2(r)+r\log(d-1)
=O_\kappa(\log j/\sqrt j)
\end{equation}
at $t=\kappa\sqrt j$, where $h_2$ is binary entropy in nats. Appendix~\ref{app:coherent} derives the specialized estimate. Coherent versus generic quantum inputs are already known to have different entangling behavior in coupled-spin systems~\cite{demkowicz2004}; \eqref{eq:coherent} identifies the contrast within this exactly symmetric, small-defect family.

Nevertheless, the construction is far in normalized Hilbert--Schmidt norm from every exactly invariant dual-unitary gate:
\begin{equation}\label{eq:distance}
\begin{aligned}
\inf_\phi\norm{U_j(t)-e^{i\phi}\swap}_{2,n}^2
&=2-2\abs{\sum_Jh_Je^{itx_J}}\\
&\longrightarrow2\qquad(t=\kappa\sqrt j).
\end{aligned}
\end{equation}
A Riemann-sum estimate gives $\sum_Jh_Je^{itx_J}=\sin t/t+O((1+t)/j)$. There is no contradiction with fixed-dimensional rigidity: both the dimension and the exchange time grow. Equation~\eqref{eq:distance} concerns the exactly symmetric joint solution set, not all symmetry-breaking dual-unitary gates or operator-norm distance to that larger set.

\subsection{Randomness and concentration}
For continuous independent phases, the standard entropy Lipschitz bound~\cite{hayden2006} and the product-torus Poincar\'e inequality give
\begin{equation}\label{eq:phase-var}
\Var_{\mathrm P}(S)\le16(\log d)^2/d\qquad(d\ge3).
\end{equation}
The input map has squared differential norm at most $2/d$, and the pure-state entropy Lipschitz constant is at most $\sqrt8\log d$, which proves \eqref{eq:phase-var}. This concentration does not follow for the finite designs from a mean-entropy comparison. The transferred $3/2$ moment does yield a weaker, dimension-independent deficit tail $\Pr\{S\le\log d-u\}\le\min\{1,C_\kappa e^{-u/2}\}$, with the design-dependent constant absorbed into $C_\kappa$.

The seed counts measure classical randomness for the specified phase law. They do not count coherent state-synthesis gates, analogue phase precision, experimental controls, or preparation complexity. Site independence is a premise of the unrestricted comparison theorem. Section~\ref{sec:information} instead controls departure from the independent reference by a quantitative information budget; bases and gates remain fixed before sampling. The result supplies no robustness theorem under symmetry breaking, no many-body transport law, and no entanglement velocity. It also gives neither a Page constant nor a limiting output spectral distribution.

\section{Reproducibility and proof status}\label{sec:verification}
The proofs of the frontier, the critical parametrix estimate, and the entropy-transfer theorem are analytic. The accompanying editable source includes all formulas, the finite polynomial recursion, exact rational coefficient data, and deterministic figure scripts. An exact-arithmetic script regenerates the ten step moments, five envelope polynomials, eight modulus coefficients, and the residual majorant in \eqref{eq:majorant}. The present figures use a separate implementation of both finite Jacobi evolutions, cross-checked against dense realignment at six spins and three critical-time coefficients. The 27 plotted spectral cases reach $j=2048$. Floating-point checks are not interval bounds and do not establish the asymptotic theorems.

For the finite transfer theorem, independently written small-dimensional controls test full-space coefficient maps, fixed random gates, unequal deterministic amplitudes, fourth-form saturation, and entropy/purity distinctions. The finite reference phase grid in those tests has the required balanced fourth moments; its noninteger moments are not asserted equal to those of continuous phases.

Retained historical Lean source and execution receipts document the finite-dimensional estimate
\begin{equation}\label{eq:lean-scope}
\E_{\mathrm P}S\ge-\log\left[\frac2d+P_{\swap U}
+\frac{1+\delta(U)^2}{d^2}\right],
\end{equation}
for independent continuous local phases, and a one-axis charge converse, under their declared hypotheses. All eight historical modules were freshly rebuilt with Lean 4.35.0 and the pinned mathlib dependency; the previously missing matrix dependency is resolved. The historical measure-theoretic modules also prove continuous product-phase pair and fourth integrals, integrability of the actual matrix entropy and fractional trace, and integral Jensen. The residual statistic $P_{\swap U}$ is not asymptotically evaluated by that historical result.

The retained finite support modules cover Gram and trace normalization, the one-axis overlap, conditional budget arithmetic, finite-vector entropy inequalities, and collision algebra. New formal blocks now construct the primitive finite-field trace character and prove actual normalized character averages, quadratic balanced-fourth moments in odd characteristic, and cubic even-fourth sign moments in characteristic two. They evaluate the fourth form for arbitrary rectangular matrix coefficients, including the binary extra pairing term. A literal coefficient-matrix and partial-trace join gives sampled output normalization and independent two-site equality of actual mean output purity between finite odd-characteristic quadratic samplers. Zero-coordinate signs are not incorrectly asserted unbiased.

A separate finite-information block proves the Gibbs variational inequality with zero weights, the complete-seed Shannon identity, and the mutual-information-plus-marginal-divergence chain rule. Explicit namespace identities join the constructed samples to the actual matrix continuous-functional-calculus entropy and trace powers $\tr\rho^{1+s}$ for every $s>0$. Under the explicitly quantified reference moment hypothesis~\eqref{eq:uniform-mgf}, with $L_\kappa\ge1$, the joined formal theorem proves the optimized cost $B+\log(B+2)+1+\log2+2\log L_\kappa$. The moment hypothesis itself remains analytic. Compiler receipts, source inventories, and axiom audits are included; no new axioms or admissions are used.

The formal boundary remains important. Neither the sharp all-matrix fourth-form \emph{inequalities}, noncommutative interpolation, the finite-to-continuous noninteger-moment and entropy comparison, differentiation at $\alpha=1$, the uniform-exponent Bessel estimate, nor the full SU(2) frontier is machine proved. The sampler purity equality is not a noninteger-moment or entropy equality. Although the fourth-form identities allow arbitrary rectangular coefficients, the formal unitary-output model uses a common finite local/output index type; it does not formalize the full unequal-dimension isometry generality of Theorem~\ref{thm:fe-transfer}. Exact finite-law and dense-matrix numerical controls separately check biased binary seeds, Gibbs-tilt equality, and the modular information curve. They support implementation checks, not the asymptotic proofs.

\section{Research method and contributions}\label{sec:methods}
This manuscript was developed within AbPh at EQP AI under Mark Gladden's direction. OpenAI models contributed substantively to mathematical exploration, derivations, proof drafts, code, literature comparison, criticism, Lean formalization, and writing. The current extension was developed and checked in a cloud workspace; local-computer work was limited to source retrieval, transfer, and packaging. The listed compiler audits and numerical checks are internal computational controls, not human peer review. The analytic arguments outside the stated formal scope have not been independently validated by an external mathematical referee.

\section{Conclusion}
The exactly invariant, exactly dual-unitary boundary is non-entangling, but its large-spin neighborhood supports nearly maximal mean entanglement. The optimal additive-order scale is set by $\log(1+j(j+1)\varepsilon)$, capped by the local output dimension. The exchange construction reaches bounded deficit at the necessary order $\varepsilon\asymp j^{-1}$ through a genuinely uniform worst-case norm estimate. A separate finite comparison shows that established short-seed local phase systems preserve this frontier up to constants. Uniform sub-purity moments also control imperfect finite randomness: an information deficiency $B$ in the complete joint seed costs at most $B+\log(B+2)+O(1)$ in the construction. Determining the optimal entropy deficit, the exact robustness constant within SU(2) exchange, whether the logarithmic budget correction is necessary, and the finite-$j$ optimizer remain open questions.

\appendix
\section{Exact rigidity and invariant tensors}\label{app:rigidity}
The two-cut uniqueness in Ref.~\cite{li2017} applies directly to the present gate conventions. Normalize $\operatorname{vec}(U)$ by $d$. Its two output legs transform as spin $j$, while its two input legs transform in the conjugate representation. Applying $Y_j$ separately to both input legs converts these dual representations to ordinary spin $j$. The relation \eqref{eq:symmetry} then becomes four-leg invariance.

Ordinary unitarity makes the $12:34$ cut maximally entangled, and unitarity of $R(U)$ makes the $13:24$ cut maximally entangled. The local $Y_j$ maps preserve these Schmidt spectra. The unique invariant tensor with these two properties is the cross-paired singlet product, up to overall phase, as stated following Lemma~3 of Ref.~\cite{li2017}. Undoing the input maps gives phase-SWAP. This identifies the exact boundary with prior classification rather than assigning new classification credit to the Casimir proof.

\section{Basis changes and normalization}\label{app:bases}
For arbitrary fixed local unitaries $E,F$, the conventions in \eqref{eq:rearrange} give exactly
\begin{align}
R(V(E\otimes F))&=(I\otimes E^{\mathrm T})R(V)(I\otimes F),\\
[V(E\otimes F)]^{T_2}&=(I\otimes F^{\mathrm T})V^{T_2}(E\otimes I).
\end{align}
Each multiplying matrix is unitary, so both singular-value lists are unchanged. This is why the phase argument permits fixed local bases without assuming the phase distribution is basis invariant. Conditioning on the entire phase vector is essential in the Rayleigh/Jensen step: $\E[R_rR_s']=\mu^2$ for every pair, so the conditional expectation of the bilinear coefficient matrix is $\mu^2M(z,w)$. The cube of its Schatten-three norm is convex. Gates or bases depending on these radii or phases would invalidate that use of conditional expectation.

The coefficient normalization can also be read off directly from \eqref{eq:Q}. The operators $T_{\ell m}/\sqrt d$ are Hilbert--Schmidt orthonormal, so the operator-Schmidt singular values of $V/d$ are $|a_\ell|/\sqrt{2\ell+1}$, repeated $2\ell+1$ times. Thus
\begin{equation}
\norm{R(V)/d}_p^p=\sum_\ell
(2\ell+1)^{1-p/2}|a_\ell|^p.
\end{equation}
There is no additional factor of $d$ in the probability distribution used in the rotor entropy bound.

For reference, the exact scalar Racah eigenvalues are
\begin{equation}\label{eq:racah-polynomial}
\begin{split}
q_{\ell,j}(x_J)=&(-1)^\ell\sqrt{2\ell+1}\\[-.3em]
&\times {}_4F_3\!\left[\begin{matrix}-\ell,\ell+1,-J,J+1\\1,-2j,2j+2\end{matrix};1\right].
\end{split}
\end{equation}
The sum terminates before a denominator can vanish; for $0\le\ell\le2j$ its finite orthogonality is $\sum_Jh_Jq_{\ell,j}(x_J)q_{k,j}(x_J)=\delta_{\ell k}$. Collecting the three-term coefficients gives \eqref{eq:racah-rec}. This is established equal-spin recoupling, not a new polynomial family.

\section{Fractional Bessel moment}\label{app:bessel}
Write $\nu=\ell+\tfrac12$, $\lambda_\ell=\ell(\ell+1)$, and $j_\ell(t)=\sqrt{\pi/(2t)}J_\nu(t)$. Krasikov's Theorem~5~\cite{krasikov2014}, with $\nu>1/2$ and parameter $|\nu^2-1/4|$, gives
\begin{equation}\label{eq:bessel-global}
|j_\ell(t)|\le t^{-1/2}|t^2-\lambda_\ell|^{-1/4}
\qquad(\ell\ge1)
\end{equation}
away from the turning value. The excluded $\ell=0$ term is $\sin t/t$ and is handled separately.

A second bound, uniform in $\nu\ge0$, is $|J_\nu(t)|\le C_0t^{-1/3}$ for $t\ge1$. To see this, use the Schl\"afli representation~\cite{dlmf}. Its oscillatory phase on $[0,\pi]$ is $\nu u-t\sin u$. On the two intervals adjacent to the endpoints, separated at $\pi/4$ and $3\pi/4$, the third derivative has magnitude at least $t/\sqrt2$. On the middle interval the second derivative has this lower bound. The van der Corput derivative estimates bound the oscillatory integral by $O(t^{-1/3})+O(t^{-1/2})$, uniformly in $\nu$. The remaining decaying integral is at most $1/t$, because $\sinh u\ge u$. Hence
\begin{equation}\label{eq:bessel-turning}
|j_\ell(t)|\le C_1t^{-5/6}.
\end{equation}
For sufficiently large $t$, split the weighted cubic sum into three regions.

\emph{Turning band.} If $|\lambda_\ell-t^2|\le t^{4/3}$, there are $O(t^{1/3})$ indices near $\ell\asymp t$ and total weight $O(t^{4/3})$. Equation~\eqref{eq:bessel-turning} makes the cubic contribution $O(t^{4/3-5/2})=O(t^{-7/6})$.

\emph{Remaining $\ell\le2t$.} The cell lengths between successive $\lambda_\ell$ are comparable to $2\ell+1$. Outside the band, a cell changes the distance from $t^2$ by $O(t)$, smaller than $t^{4/3}$. Thus
\begin{equation}
\sum_{\substack{1\le\ell\le2t\\|\lambda_\ell-t^2|>t^{4/3}}}
\frac{2\ell+1}{|t^2-\lambda_\ell|^{3/4}}=O(t^{1/2}),
\end{equation}
by comparison with the integral of $|t^2-u|^{-3/4}$ over $0\le u\le4t^2+2t$. Multiplying by $t^{-3/2}$ from \eqref{eq:bessel-global} cubed yields $O(t^{-1})$.

\emph{Tail $\ell>2t$.} The defining series and Stirling's lower bound give
\begin{equation}
|J_\nu(t)|\le\frac{(t/2)^\nu}{\Gamma(\nu+1)}
\exp\!\left[\frac{t^2}{4(\nu+1)}\right]
\le\frac{e^{-a\nu}}{\sqrt{2\pi\nu}},
\end{equation}
where $a=\log4-1-1/16>0$, since $\nu\ge2t$. The weighted cubic tail is exponentially small. The bounded interval of $t\ge1$ omitted by these comparisons is absorbed into $C_B$. These three estimates prove \eqref{eq:bessel-cubic} without fixed-order asymptotics or a proposed sharp coefficient.

\section{Critical approximation coefficients}\label{app:coefficients}
The finite operators used in \eqref{eq:ak} are
\begin{align}
L_1={}&x\partial+\tfrac12(x^2-1)\partial^2,\\
L_2={}&\tfrac x2\partial^2+\tfrac{3x^2+2x-1}{6}\partial^3
+\tfrac{x^3+x^2-x-1}{12}\partial^4,\\
L_3={}&\tfrac x6\partial^3+\tfrac{5x^2+4x-1}{24}\partial^4
+\tfrac{2x^3+3x^2-1}{30}\partial^5\nonumber\\
&+\tfrac{x^4+2x^3-2x-1}{180}\partial^6,\\
L_4={}&\tfrac{x}{24}\partial^4+\tfrac{7x^2+6x-1}{120}\partial^5
+\tfrac{3x^3+5x^2+x-1}{120}\partial^6\nonumber\\
&+\left(\tfrac{x^4}{252}+\tfrac{x^3}{105}+\tfrac{x^2}{210}
-\tfrac{x}{315}-\tfrac1{420}\right)\partial^7\nonumber\\
&+\tfrac{x^5+3x^4+2x^3-2x^2-3x-1}{5040}\partial^8.
\end{align}
Here $\partial=\partial_x$. The first two envelope polynomials are
\begin{align}
a_1={}&-xt^2/2+i(x^2-1)t^3/6,\\
a_2={}&-\tfrac{(x^2-1)^2t^6}{72}
-\tfrac{i(x^2-1)(10x+1)t^5}{60}\nonumber\\
&+\tfrac{(12x^2+2x-5)t^4}{24}+\tfrac{ixt^3}{3}.
\end{align}
Table~\ref{tab:polynomials} gives the higher coefficients in the compact form $a_k(t,x)=\sum_p t^p A_{k,p}(x)$. Together with $a_0=1$, these are an explicit finite description of $Y_4$.

\begin{table*}[tb]
\centering\normalsize
\begin{tabular}{ccl}
\toprule
$k$ & $p$ & $A_{k,p}(x)$ in $a_k(t,x)=\sum_p t^pA_{k,p}(x)$\\
\midrule
3 & 9 & $\displaystyle - \frac{i \left(x - 1\right)^{3} \left(x + 1\right)^{3}}{1296}$\\[3pt]
3 & 8 & $\displaystyle \frac{\left(x - 1\right)^{2} \left(x + 1\right)^{2} \left(15 x + 2\right)}{720}$\\[3pt]
3 & 7 & $\displaystyle \frac{i \left(x - 1\right) \left(x + 1\right) \left(934 x^{2} + 224 x - 231\right)}{5040}$\\[3pt]
3 & 6 & $\displaystyle - \frac{468 x^{3} + 138 x^{2} - 325 x - 56}{720}$\\[3pt]
3 & 5 & $\displaystyle - \frac{i \left(101 x^{2} + 26 x - 31\right)}{120}$\\[3pt]
3 & 4 & $\displaystyle \frac{7 x}{24}$\\[3pt]
\midrule
4 & 12 & $\displaystyle \frac{\left(x - 1\right)^{4} \left(x + 1\right)^{4}}{31104}$\\[3pt]
4 & 11 & $\displaystyle \frac{i \left(x - 1\right)^{3} \left(x + 1\right)^{3} \left(20 x + 3\right)}{12960}$\\[3pt]
4 & 10 & $\displaystyle - \frac{\left(x - 1\right)^{2} \left(x + 1\right)^{2} \left(8290 x^{2} + 2310 x - 1393\right)}{302400}$\\[3pt]
4 & 9 & $\displaystyle - \frac{i \left(x - 1\right) \left(x + 1\right) \left(20710 x^{3} + 7818 x^{2} - 10128 x - 1993\right)}{90720}$\\[3pt]
4 & 8 & $\displaystyle \frac{37612 x^{4} + 16344 x^{3} - 35808 x^{2} - 11524 x + 4401}{40320}$\\[3pt]
4 & 7 & $\displaystyle \frac{i \left(1504 x^{3} + 646 x^{2} - 822 x - 197\right)}{840}$\\[3pt]
4 & 6 & $\displaystyle - \frac{1010 x^{2} + 324 x - 257}{720}$\\[3pt]
4 & 5 & $\displaystyle - \frac{19 i x}{60}$\\[3pt]
\bottomrule
\end{tabular}
\caption{Exact higher envelope coefficients, obtained by the finite recursion \eqref{eq:ak}. Factored forms are used only for readability.}\label{tab:polynomials}
\end{table*}

The squared-modulus controls are summarized in Table~\ref{tab:modulus}. Each coefficient has time degree at least two, so for $t\ge1$ its absolute value is bounded by its listed coefficient norm times the highest power. Dividing the $q^r$ term by $qt^2$ gives the uniform order $q^{r-1}t^{m_r-2}$; at $t\le K\sqrt j$ the corresponding largest powers of $j$ are $j^{-1},j^{-2},j^{-3},j^{-2},j^{-2},j^{-3},j^{-3}$ for $r=2,\ldots,8$. This proves \eqref{eq:modulus-small}.

\begin{table}[tb]
\centering\small
\begin{tabular}{rrl}
\toprule
$r$ & $m_r$ & Coefficient $\ell^1$ norm\\
\midrule
1 & 2 & $1$\\
2 & 4 & $11/6$\\
3 & 6 & $701/180$\\
4 & 8 & $13487/1260$\\
5 & 14 & $2669617/777600$\\
6 & 18 & $8680145923/4115059200$\\
7 & 20 & $32720879003/8230118400$\\
8 & 24 & $24153740099743/4232632320000$\\
\bottomrule
\end{tabular}
\caption{Exact polynomial controls for $[q^r](|A_4|^2-1)$, with coefficients expanded in $x,t$ and maximum time degree $m_r$. The first coefficient is $-xt^2$.}\label{tab:modulus}
\end{table}

The accompanying exact-arithmetic calculation implements the following finite verification, so the constant in \eqref{eq:majorant} is reproducible without fitted parameters. First it reduces each rational expression \eqref{eq:moments} modulo $J^2+J-2c(x+1)$ and substitutes $c=1/q$. Second it forms $L_1,\ldots,L_4$ and integrates the polynomial recursion \eqref{eq:ak}. Third it expands \eqref{eq:residual}, verifies the degree constraints, and adds the coefficientwise majorant of \eqref{eq:taylor-remainder}. Finally it replaces each monomial coefficient $Cq^rt^px^b$ by $|C|/(p+1)$ and sums. This gives the rational number \eqref{eq:majorant}. Every operation is over exact rational real and imaginary parts. The script also verifies each recurrence residual and each modulus degree exactly. Such finite identities support the analytic Taylor/Duhamel argument; symbolic agreement alone does not prove its functional-analytic or asymptotic steps.

\section{Critical Haar purity}\label{app:purity}
For the Legendre coefficient vector, the fourth-moment sum is
\begin{equation}\label{eq:bessel-purity}
\begin{aligned}
B_2(t)&=\sum_{\ell\ge0}(2\ell+1)j_\ell(t)^4\\
&=\frac1{2t^2}\int_0^{2t}\frac{\sin^2v}{v}\,dv\\
&=\frac{\gamma+\log(4t)-\operatorname{Ci}(4t)}{4t^2}
\qquad(t>0).
\end{aligned}
\end{equation}
Let $A_t$ have kernel $e^{itn\cdot m}$ on the sphere with normalized area measure. The kernel of $A_tA_t^\dagger$ is $\sin(t|n-n'|)/(t|n-n'|)$. Its squared Hilbert--Schmidt norm equals the first sum in \eqref{eq:bessel-purity}: the singular values of $A_t$ are $|j_\ell(t)|$, each with multiplicity $2\ell+1$. Integrating over $n\cdot n'\in[-1,1]$ and substituting $v=t\sqrt{2-2n\cdot n'}$ gives the middle expression. The last follows from the definition of the cosine integral.

The weighted norm $\norm a_{4,w}=(\sum_\ell|a_\ell|^4/(2\ell+1))^{1/4}$ is at most $\norm a_2$, so
\begin{equation}
|P_{V_j(t)}^{1/4}-B_2(t)^{1/4}|\le\eta(j,t).
\end{equation}
At $t=\kappa\sqrt j$, the ratio of the error to $B_2(t)^{1/4}$ is $O_\kappa(j^{-1/4}(\log j)^{-1/4})$, hence tends to zero. Therefore
$P_{V_j(t)}\sim(\log j)/(8\kappa^2j)$.
The other terms in \eqref{eq:haar-purity} are $O(1/j)$ or smaller, proving \eqref{eq:purity-asymptotic}. The universal lower bound on Haar mean purity, $2/(d+1)$, follows from the same identity and $P_W\ge d^{-2}$, but is not attained at this critical scaling to leading order. No critical purity optimality is claimed.

\section{Coherent products and phases}\label{app:coherent}
Let the coherent input directions evolve under the classical mean-field equations for $X$. Their moving product is generated, up to a scalar phase, by
\begin{equation}
H_{\rm mf}=\frac j c(n_2\cdot\mathbf S_1+n_1\cdot\mathbf S_2)
-\frac{j^2}c n_1\cdot n_2.
\end{equation}
On that product,
\begin{equation}
X-H_{\rm mf}=c^{-1}(\mathbf S_1-jn_1)\cdot(\mathbf S_2-jn_2).
\end{equation}
Writing $\ket\Phi=\ket{n_1}\otimes\ket{n_2}$ for the moving coherent product, the coherent covariance identity gives exactly
\[
\begin{aligned}
\norm{(X-H_{\rm mf})\ket\Phi}&=\frac{j}{2c}(1-n_1\cdot n_2)\\
&\le\frac jc=\frac1{j+1}.
\end{aligned}
\] Unitary Duhamel thus gives vector error at most $r=t/(j+1)$, uniformly in the initial directions. Partial trace cannot increase trace distance, and distance to a pure product reference bounds the output entropy by $h_2(r)+r\log(d-1)$ once $r$ is in the increasing range of this expression. This proves \eqref{eq:coherent}. The sign convention for time evolution reverses both exact and mean-field generators and does not change the norm bound.

For \eqref{eq:distance}, the mesh $x_J$ has spacing at most $2/(j+1)$. Its trapezoidal weights for uniform measure on $[-1,1]$ equal $h_J[1+O(1/j^2)]$ away from the endpoint adjustment; the missing terminal interval and endpoint discrepancy have total weight $O(1/j)$. A Lipschitz Riemann-sum bound for $e^{itx}$ therefore gives the stated error $O((1+t)/j)$.

Finally, for continuous phases a differential $(u,v)$ of the two phase vectors gives
\begin{equation}
\norm{d(a\otimes b)}\le\frac{\norm u+\norm v}{\sqrt d}
\le\sqrt{2/d}\norm{(u,v)}.
\end{equation}
The entropy Lipschitz bound in Ref.~\cite[Lemma~III.2]{hayden2006}, converted to natural logarithms, yields $\norm{\nabla S}^2\le16(\log d)^2/d$ almost everywhere. The flat $2d$-torus has Poincar\'e constant one: every nonconstant Fourier mode has Laplacian eigenvalue at least one. Applying this inequality to the Lipschitz entropy function proves \eqref{eq:phase-var}. A finite phase design does not carry this torus geometry, so the proof supplies no design concentration theorem.

\FiniteEntropyAppendix
\section{Uniform moments below purity}\label{app:uniform-moments}
This appendix extends the $\alpha=3/2$ estimate; it is not part of the previously stated cubic bound. Write $3/2\le\alpha<2$ and $p=2\alpha$. The classical Gaussian noncommutative Khintchine inequality has an upper row/column constant bounded uniformly for $3\le p\le4$; its usual $O(\sqrt p)$ constants suffice~\cite{pisier2017}. Rectangular zero-padding and real-to-complex conversion cost only bounded factors. Applying this inequality twice to the block row and column in~\eqref{eq:four-grams}, with the same literal terminal Grams, gives
\begin{equation}\label{eq:general-fourgram}
\begin{split}
 \E_{\mathrm P}\tr\rho_A^\alpha\le C\big[&2d^{1-\alpha}
  +\norm{R(V)/d}_{2\alpha}^{2\alpha}\\
  &+\norm{V^{T_2}/d}_{2\alpha}^{2\alpha}\big],
\end{split}
\end{equation}
where $C$ is absolute on this exponent interval. Before input normalization the two trivial terms are $d^{1+\alpha}$ each. Dividing by $d^{2\alpha}$ gives $d^{1-\alpha}$. Conditional Jensen on the whole matrix, as in Appendix~\ref{app:bases}, multiplies the Gaussian bound by $\mu^{-4\alpha}$; this is uniformly bounded. This calculation keeps both powers of $d$ and both uses of Khintchine explicit.

Define $B_\alpha(t)=\sum_{\ell\ge0}(2\ell+1)|j_\ell(t)|^{2\alpha}$. The bounds in Appendix~\ref{app:bessel} imply
\begin{equation}\label{eq:uniform-bessel}
 B_\alpha(t)\le\frac{C_B}{2-\alpha}\,t^{2-2\alpha}
 \quad(t\ge1,\ 3/2\le\alpha<2)
\end{equation}
with one absolute $C_B$. In the turning band the total weight is $O(t^{4/3})$, so~\eqref{eq:bessel-turning} gives a contribution $O(t^{(4-5\alpha)/3})$. It is at most $O(t^{2-2\alpha})$, because $(\alpha-2)/3\le0$. Powers of the constant in~\eqref{eq:bessel-turning} remain bounded for $3\le2\alpha\le4$.

Away from the band and with $\ell\le2t$, the same finite-cell comparison as in Appendix~\ref{app:bessel} is uniform in the exponent. The global bound gives at most
\begin{equation}
 C t^{-\alpha}\int_0^{5t^2}|t^2-u|^{-\alpha/2}\,du
 \le\frac{C'}{2-\alpha}t^{2-2\alpha}.
\end{equation}
For all sufficiently large $t$, adjoining cells have distances from the turning value within an absolute factor, since the cell size is $O(t)$ and the removed distance is $t^{4/3}$. Enlarging the integration interval to include the omitted band only increases the positive bound. The $\ell=0$ term is at most $t^{-2\alpha}$. The series tail $\ell>2t$ is exponentially small uniformly in the exponent. On a bounded interval $1\le t\le t_0$, the same tail and finitely many bounded terms give a uniform bound; $t^{2\alpha-2}\le t_0^2$ absorbs the scale. This proves~\eqref{eq:uniform-bessel}. The factor $(2-\alpha)^{-1}$ is retained rather than concealed in an exponent-dependent constant.

For coefficient vectors use the weighted norm
\begin{equation}
 \norm a_{2\alpha,w}=
 \left(\sum_\ell(2\ell+1)^{1-\alpha}|a_\ell|^{2\alpha}\right)^{1/(2\alpha)}.
\end{equation}
It is bounded by $\norm a_2$ for $\alpha\ge1$. Minkowski and the all-rank vector estimate~\eqref{eq:eta} imply
\begin{equation}
 \norm{R(V_j(t))/d}_{2\alpha}^{2\alpha}
 \le8\big[B_\alpha(t)+\eta(j,t)^{2\alpha}\big].
\end{equation}
For $1\le t\le K\sqrt j$, uniformly over the exponent interval,
\begin{equation}
 t^{(\alpha-1)/\alpha}\eta(j,t)
 \le C_K j^{-1/(2\alpha)}\le C_K j^{-1/4}.
\end{equation}
Thus the finite Racah contribution is bounded by $C_K(2-\alpha)^{-1}t^{2-2\alpha}$, with one spin threshold. The partial-transpose term is at most $d^{2-2\alpha}(1+\delta)^{\alpha}$, and the established uniform defect estimate bounds this factor independently of $\alpha$. Equation~\eqref{eq:general-fourgram} yields, for $s=\alpha-1$,
\begin{equation}\label{eq:alltime-moment}
 \E_{\mathrm P}\tr\rho_A^{1+s}
 \le\frac{C_K}{1-s}\big[d^{-s}+t^{-2s}\big],
 \quad 1/2\le s<1.
\end{equation}
The finite transfer theorem adds the factor $K_d^{2s}\le9$. At $t=\kappa\sqrt j$, the powers of $d/t^2$ are uniformly bounded for $s\in[1/2,1)$; this proves~\eqref{eq:uniform-mgf}. Multiplication by $\min(d,t^2)^s$ in~\eqref{eq:alltime-moment} instead gives the all-budget lower construction~\eqref{eq:imperfect-frontier-lower}. Neither proof supplies the $s=1$ endpoint or a numerical optimal entropy constant.

\end{document}